\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor,pict2e}
\definecolor{sea}{HTML}{006864}
\definecolor{rust}{HTML}{AA4218}
\definecolor{band}{HTML}{DCEFEA}
\usepackage[hcentering,width=150mm,height=233mm,headheight=14pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{deep}{HTML}{123F59}
\definecolor{citegreen}{HTML}{005C5A}
\hypersetup{pdftitle={Pointwise moduli of Davenport series and Diophantine approximation},pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers XLII},colorlinks=true,citecolor=citegreen,urlcolor=citegreen,linkcolor=deep}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}

\begin{document}
\title[Pointwise moduli of Davenport series]{Pointwise moduli of Davenport series\\ and Diophantine approximation}
\author{Rui Hao}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\hh}{\mathcal H}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cM}{\mathcal M}
\date{}
\dedicatory{\upshape This is the forty-second paper in the series \emph{Complex Geometry of Integers}.}
\begin{abstract}
We give a two-sided estimate for the pointwise modulus of a Davenport
series with complex coefficients of order $O(n^{-\sigma})$, where
$1<\sigma<2$. We assume a variation bound on each dyadic block and a
lower bound on the jumps at reduced fractions. At every irrational
point, the convergents of its continued fraction determine a single
function that tests all nondecreasing moduli with nonincreasing ratio to
the radius. The comparison constants are uniform in the point and
the modulus. We characterize attainment of the critical
Hölder order and obtain a simultaneous spectrum for countably many
translations on the normalized diagonal. Positive coefficients with the same jump bounds can
give a smaller exponent at a prescribed badly approximable point.
\end{abstract}
\maketitle
\noindent\textbf{\color{deep}A jump outside the interval.}
Let $\psi$ be the centered sawtooth of period one, equal to $t-1/2$
on $(0,1)$ and zero at integers. The function
$H(x)=\sum_{n\ge1} n^{-3/2}\psi(nx)$ has a jump of magnitude
$J_q=\zeta(3/2)q^{-3/2}$ at each reduced fraction $p/q$.
Consider the interval $I=[\pi-r,\pi+r]$ with $r=10^{-7}$.

\smallskip
{\centering
\begingroup\setlength{\unitlength}{1pt}
\begin{picture}(416,67)
\sffamily\scriptsize
\color{band}\polygon*(66,25)(238,25)(238,44)(66,44)
\color{sea}\linethickness{.65pt}
\polyline(66,25)(66,44)(238,44)(238,25)
\color{deep}\linethickness{.5pt}
\polyline(14,34)(404,34)
\put(152,34){\circle*{3.6}}
\put(152,53){\makebox(0,0){$\pi$}}
\color{sea}\put(66.60,34){\circle*{5}}
\polyline(66.60,34)(66.60,46)
\put(66.6,54){\makebox(0,0){$75948/24175$}}
\put(66,15){\makebox(0,0){$\pi-r$}}
\put(238,15){\makebox(0,0){$\pi+r$}}
\put(152,15){\makebox(0,0){Inside $I$}}
\color{rust}\put(381.42,34){\circle*{5}}
\polyline(381.42,34)(381.42,46)
\put(381.42,54){\makebox(0,0){$355/113$}}
\put(352,15){\makebox(0,0){$2.668\,r$ from $\pi$}}
\end{picture}\endgroup\par}
\noindent The largest jump in $I$ occurs at
$\textcolor{sea}{75948/24175}$ and has magnitude
$J_{24175}\approx6.9500\cdot10^{-7}$. Zu Chongzhi's approximation
$\textcolor{rust}{355/113}$ lies outside $I$ at distance
$d=355/113-\pi$. At least one of the two limits of $H$ there differs from
$H(\pi)$ by $J_{113}/2$ or more. Even after the discount $r/d$,
this gives
\[
 \Omega_\pi(r)\ge\frac{r}{2d}J_{113}
 \approx4.0762\cdot10^{-4}
 \approx\textcolor{rust}{586.51}\,J_{24175}.
\]
The factor compares a lower bound for the weighted modulus
\eqref{eq:omega} with the largest single jump inside $I$.
It gives no such lower bound for the oscillation restricted to $I$.

\medskip
\noindent\textbf{\color{deep}Two weights at the golden section.}
At $\xi=(\sqrt5-1)/2$, replace the coefficients $n^{-3/2}$ by
$n^{-3/2}(1+\tfrac12\sin(2\pi n\xi))$ and call the new sum $G$.
Every jump magnitude stays between one half and three halves of its
original size. The increments satisfy
\[
 H(\xi+u)-H(\xi)=O(|u|^{3/4}),\qquad
 G(\xi+u)-G(\xi)\sim\tfrac12|u|^{1/2}.
\]
The respective pointwise exponents are $3/4$ and $1/2$.
Section~\ref{sec:finite} derives both examples. The distinction
rests on how the weights vary within each block of frequencies.

\section{A modulus determined by rational jumps}
Let $\psi(t)=t-\lfloor t\rfloor-1/2$ off the integers and $\psi(t)=0$
on the integers. Fix $1<\sigma<2$. Consider
\[
 F(x)=\sum_{n\ge1}b_n\psi(nx),\qquad b_n\in\C .
\]
For positive constants $C,c$ assume, for all positive integers $n,N,q$,
\begin{align}
 |b_n|&\le Cn^{-\sigma},&
 \sum_{N\le n<2N}|b_{n+1}-b_n|&\le C N^{-\sigma},
                  \label{eq:var}\\
 |J_q|&\ge c q^{-\sigma},&
 J_q&=\sum_{k\ge1}b_{kq}.\label{eq:jump}
\end{align}
The series converges uniformly. At a reduced fraction $p/q$ the right
limit minus the left limit is $-J_q$. At every irrational point $F$
is continuous.

A jump near $x$ forces a lower bound on the oscillation about $x$.
The upper bound also needs information from outside the interval
under consideration. For irrational $x$ and $0<r\le1$, define
\begin{align}
 \Omega_x(r)&=\sup_{0<|u|\le1}|F(x+u)-F(x)|
                           \min\{1,r/|u|\},\label{eq:omega}\\
 \cJ_x(r)&=\sup_{\substack{(p,q)=1,\ q\ge1\\0<|x-p/q|\le1}}
                q^{-\sigma}\min\{1,r/|x-p/q|\}.\label{eq:J}
\end{align}
Call a continuous nondecreasing function $\phi$ on $[0,1]$ admissible
if it vanishes at zero, is positive elsewhere and $\phi(r)/r$ is
nonincreasing. The function $\Omega_x$ is the least nonnegative
majorant of the radial oscillation with these two monotonicities.
Indeed every term in \eqref{eq:omega} has them, and any such majorant
dominates each term. Continuity at zero follows by splitting the
supremum at a small fixed $|u|$. The two monotonicities give continuity
on $(0,1]$. A finite-denominator truncation gives the corresponding
continuity at zero for $\cJ_x$.

\begin{theorem}\label{thm:main}
Under \eqref{eq:var} and \eqref{eq:jump}, for every irrational $x$
with regular continued fraction convergents $p_j/q_j$,
\begin{equation}\label{eq:main}
 \Omega_x(r)\asymp\cJ_x(r)
 =\sup_{j\ge0}\min\left\{q_j^{-\sigma},
              \frac{r q_j^{1-\sigma}}{|q_jx-p_j|}\right\}
 \qquad(0<r\le1).
\end{equation}
For every admissible $\phi$,
\begin{equation}\label{eq:phi}
 \sup_{0<|u|\le1}\frac{|F(x+u)-F(x)|}{\phi(|u|)}
 \asymp \sup_{j\ge0}\frac{q_j^{-\sigma}}{\phi(|x-p_j/q_j|)} .
\end{equation}
The constants depend only on $c,C,\sigma$. Both sides of
\eqref{eq:phi} may be infinite.
\end{theorem}

For example, take $b_n=n^{-\beta}$ with $\Re\beta=\sigma$.
The derivative of $t^{-\beta}$ gives \eqref{eq:var}, and
$J_q=q^{-\beta}\zeta(\beta)$ gives \eqref{eq:jump} by the Euler product.
For real $\beta$ the pointwise exponent of this Hecke function provides
a benchmark for the general criterion. See Jaffard \cite{J,Slides} for background on
Davenport expansions and their relation to Diophantine approximation,
and Jaffard, Liao and Zhang \cite{PJ} on pure jump series.
Our comparison treats complex weights at every scale and decides
attainment at the critical order.

Durand and Jaffard \cite[Theorem 1 and Sections 9.1--9.3]{DJ} study
sparse coefficients and discuss the difficulties of the nonsparse
case. Their Proposition~8 in the preprint gives a compensated example
at zero in which the jump bound on the exponent is strict. In
Section~\ref{sec:counter} we prescribe a badly approximable irrational
point and retain positive coefficients and two-sided jump bounds at
every denominator. The factor in \eqref{eq:J} also allows a jump
outside the radius $r$ to contribute.

In \cite[Theorem 1.1]{Hao}
a global strong variation estimate gives the threshold $p\sigma>2$
under corresponding size and jump bounds, with a right-continuous
convention. A global variation bound alone does not locate pointwise
oscillations. We use the midpoint convention at the jumps.

\section{The least denominator in an interval}
\begin{lemma}\label{lem:grid}
Let $z=x+u$, $r=|u|\in(0,1]$, and let $a/q$ have the least
denominator among reduced fractions in $[x-r,x+r]$. Under
\eqref{eq:var},
\[
 |F(z)-F(x)|\ll_{C,\sigma} q^{-\sigma}+r q^{2-\sigma}.
\]
\end{lemma}
\begin{proof}
For $n<q$ there is no integer on the segment with endpoints $nx,nz$.
These terms contribute at most $Cr\sum_{n<q}n^{1-\sigma}
\ll_{C,\sigma}r q^{2-\sigma}$. For the rest put $N=kq$, $k\ge1$,
and $\Delta_j=\psi((N+j)z)-\psi((N+j)x)$ for $0\le j<q$.
We need two bounds,
\begin{equation}\label{eq:two}
 \left|\sum_{j<q}\Delta_j\right|\ll1+q^2r,\qquad
 \sum_{j<q}|\Delta_j|\ll1+qNr .
\end{equation}
For the signed bound take $w=x,z$ separately. The points
$Nw+ja/q$ form a translated uniform grid modulo one. Their sawtooth
sum is $\psi(qNw)$. Indeed, in increasing order their representatives
in $[0,1)$ are $(j+\theta)/q$, $0\le j<q$, with
$\theta=qNw-\lfloor qNw\rfloor$. Summing gives $\theta-1/2$ for
$\theta>0$. At $\theta=0$ the midpoint convention gives zero.
Each point moves at most $2qr$ on passing to $(N+j)w$. At most $2+4q^2r$ points
cross or meet an integer. Each costs at most
one, and the remaining changes sum in absolute value to at most
$2q^2r$. Subtract the two estimates.

For the absolute bound the actual displacement from $(N+j)x$ to
$(N+j)z$ is at most $2Nr$. A crossing places $Nx+ja/q$ within
$2Nr+qr\le3Nr$ of an integer. Counting on this grid gives
$O(1+qNr)$ possible crossings, with all other changes costing at
most $2qNr$ in total. These bounds also hold when the indicated
neighborhoods cover the circle.

Replace the weights in each block by $b_N$. The signed bound gives
a total $O_{C,\sigma}(q^{-\sigma}(1+q^2r))$ for the constant parts.
For the remainder let $V_k=\sum_{N\le n<N+q}|b_{n+1}-b_n|$.
The cost in this block is $O(V_k(1+kq^2r))$. For $K=1,2,4,\ldots$,
\[
 \sum_{K\le k<2K}V_k(1+kq^2r)
 \ll C(Kq)^{-\sigma}(1+Kq^2r).
\]
Here the $q$-term blocks partition $[Kq,2Kq)$ and
$\sum_{K\le k<2K}V_k\le C(Kq)^{-\sigma}$ by \eqref{eq:var}.
Both geometric sums converge since $\sigma>1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The two limits at $p/q$ differ by at least $cq^{-\sigma}$. At least
one differs from $F(x)$ by at least half this much. Passing to the limit in
\eqref{eq:omega} gives $\Omega_x(r)\ge(c/2)\cJ_x(r)$. A rational
cannot lie at distance exactly one from an irrational $x$.

Take $r=|u|$ in Lemma~\ref{lem:grid}. Its first term is at most
$\cJ_x(r)$. If $q=1$ this absorbs the second. For $q>1$, the least
circular gap among $0,x,\ldots,(q-1)x$ modulo one gives, after
reduction, a fraction $p/d$ with
\[
 d<q,\qquad r<t=|x-p/d|\le1/(dq).
\]
Minimality of $q$ gives the strict inequality. Hence
\[
 \cJ_x(r)\ge d^{-\sigma}r/t\ge rq d^{1-\sigma}\ge rq^{2-\sigma}.
\]
Thus $|F(x+u)-F(x)|\ll\cJ_x(|u|)$. Since $\cJ_x(r)$ is nondecreasing and
$\cJ_x(r)/r$ is nonincreasing, taking the supremum in
\eqref{eq:omega} gives $\Omega_x(r)\ll\cJ_x(r)$.

Given $d\ge1$, take the largest $j$ with $q_j\le d$. This handles
a repeated initial denominator $1$. The best approximation property
of the second kind gives $|dx-p|\ge|q_jx-p_j|$. For completeness,
write $(p,d)$ in the unimodular basis of consecutive convergents
with indices $j,j+1$. If the second coefficient is zero the claim
is immediate. Otherwise $0<d<q_{j+1}$ forces nonzero coefficients
of opposite signs. The corresponding errors add in absolute value
because convergent errors alternate. Now both entries in
$\min(d^{-\sigma},rd^{1-\sigma}/|dx-p|)$ are bounded by those
for the $j$th convergent. All convergents lie within distance one.
This proves the equality in \eqref{eq:main}.

Finally, for $0<t\le1$,
$\sup_{0<r\le1}\min(1,r/t)/\phi(r)=1/\phi(t)$.
Divide both sides of \eqref{eq:main} by $\phi(r)$, take the supremum
over $r$, and interchange the two suprema on each side.
The identity now gives
\eqref{eq:phi}.
\end{proof}

\section{Critical exponents and moduli}
Let $h_F(x)$ be the supremum of the $\alpha>0$ for which $F(x+u)$
agrees with a polynomial in $u$ of degree $<\alpha$ up to
$O(|u|^\alpha)$ near zero, with value zero if no such $\alpha$ exists.
For irrational $x$ write $\mu(x)$ for its irrationality exponent,
the supremum of the $\lambda$ for which $|x-p/q|<q^{-\lambda}$
infinitely often in reduced fractions. Set
\[
 c_\lambda(x)=\inf_{q\ge1,\,p\in\Z}q^\lambda |x-p/q|.
\]
\begin{corollary}\label{cor:power}
For irrational $x$ and $0<\alpha\le\sigma/2$,
\[
 \sup_{0<|u|\le1}\frac{|F(x+u)-F(x)|}{|u|^\alpha}
      \asymp c_{\sigma/\alpha}(x)^{-\alpha}.
\]
The constants are uniform in $\alpha$. Moreover
\[
 h_F(x)=
 \begin{cases}
 0,&x\in\Q,\\
 \sigma/\mu(x),&x\notin\Q,
 \end{cases}
 \qquad \sigma/\infty=0 .
\]
For finite $\mu(x)$ the critical order is attained exactly when
$c_{\mu(x)}(x)>0$. In particular $h_F(x)=\sigma/2$ exactly when
$\mu(x)=2$. The estimate $|F(x+u)-F(x)|=O(|u|^{\sigma/2})$
holds exactly at badly approximable points.
\end{corollary}
\begin{proof}
Apply \eqref{eq:phi} with $\phi(r)=r^\alpha$, equivalently taking
all reduced fractions by \eqref{eq:J}. Reduction only decreases the
quantity minimized in $c_\lambda$, and a nearest integer gives a
candidate at most $1/2$. This proves the norm estimate.
If $\lambda>\mu(x)$ then $c_\lambda(x)>0$, and for
$\lambda<\mu(x)$ it vanishes. If a polynomial estimate of order
$\alpha>\sigma/\mu(x)$ held with constant $A$, choose
$\sigma/\alpha<\lambda<\mu(x)$. At every sufficiently close
approximant with $|x-p/q|<q^{-\lambda}$, the two one-sided limits
of the polynomial coincide. Thus
\[
 c q^{-\sigma}\le 2A|x-p/q|^\alpha<2Aq^{-\lambda\alpha},
\]
which is impossible along unbounded denominators. The exponent
is below one by Dirichlet approximation. At a rational point the
jump itself gives exponent zero.
\end{proof}

\begin{example}[A logarithmic correction]
Let $0<\alpha\le\sigma/2$ and $\eta\in\R$. For all sufficiently
small $r$ the function $r^\alpha(\log(e/r))^\eta$ is admissible
locally and extends by a constant to the rest of $[0,1]$.
The corresponding estimate at $x$ holds exactly when
\[
 \sup_{j\ge0}
 \frac{q_j^{\alpha-\sigma}q_{j+1}^{\alpha}}
      {(\log(e q_j q_{j+1}))^\eta}<\infty .
\]
Indeed $|x-p_j/q_j|$ lies between $1/(q_j(q_j+q_{j+1}))$
and $1/(q_jq_{j+1})$ by the continued fraction formula.
\end{example}

The use of a majorant in \eqref{eq:omega} matters even for real
$b_n=n^{-\sigma}$. Write $H_\sigma$ for the corresponding sum.
As an irrational $r\downarrow0$, Riemann sums give
\[
 r^{1-\sigma}\big(H_\sigma(r)+\zeta(\sigma)/2\big)
 \longrightarrow \int_0^\infty (t-\lfloor t\rfloor)t^{-\sigma}\dd t>0.
\]
The tails are bounded by integration of $t^{1-\sigma}$ near zero and
$t^{-\sigma}$ at infinity. Subtracting the asymptotics at $r$ and
$2r$ gives oscillation at least a constant times $r^{\sigma-1}$
on $[r,2r]$. Its largest jump is $O(r^\sigma)$ because every
fraction in this interval has denominator at least $1/(2r)$.
Conversely, $|\psi(nt)+1/2|\le\min(nt,1)$ for $t>0$.
Splitting the sum at $1/r$ bounds the oscillation on $[r,2r]$
by $O(r^{\sigma-1})$. With $x=3r/2$ and $\rho=r/2$ the jump at
zero still forces $\Omega_x(\rho)\ge\zeta(\sigma)/6$ by
\eqref{eq:omega}. Thus the largest internal jump, the actual
oscillation and the weighted modulus can have three different scales.

\section{Positive weights with a smaller exponent}\label{sec:counter}
The size of every jump can remain comparable to that of the Hecke
function while the pointwise exponent decreases. The following
example uses a prescribed badly approximable irrational $\xi$.
\begin{theorem}\label{thm:counter}
Let $\xi$ be badly approximable and $0<\eps<1$. Put
$b_n=n^{-\sigma}(1+\eps\sin(2\pi n\xi))$.
Every $J_q$ lies between $(1-\eps)\zeta(\sigma)q^{-\sigma}$
and $(1+\eps)\zeta(\sigma)q^{-\sigma}$. Yet
\[
 \lim_{u\to0}\frac{F(\xi+u)-F(\xi)}{|u|^{\sigma-1}}
   =\frac{\eps}{2\pi}\int_0^\infty
                 (1-\cos(2\pi t))t^{-\sigma}\dd t>0 .
\]
In particular $h_F(\xi)=\sigma-1<\sigma/2$.
\end{theorem}
\begin{proof}
Positivity gives the jump bounds. The unperturbed term is
$O(|u|^{\sigma/2})$ in the increment by Corollary~\ref{cor:power}.
Write $r=|u|$, $\tau=\operatorname{sgn}u$, and let
\[
 G_\tau(t,v)=\sin(2\pi v)\big(\psi(v+\tau t)-\psi(v)\big).
\]
The normalized perturbation is
$\eps r\sum_{n\ge1}(nr)^{-\sigma}G_\tau(nr,n\xi)$.
For $t<1$ a segment crossing an integer starts within $t$ of one,
so its sine factor has size at most $2\pi t$. Without a crossing
the change is $t$ in absolute value. Thus
$|G_\tau(t,v)|\ll\min(t,1)$, uniformly also at integer endpoints.
This gives uniformly negligible contributions for $nr$ near zero
and near infinity as the cutoffs recede.

On a compact positive $t$-interval the marked Riemann sums converge
to the integral in $\dd t\dd v$, $0\le v\le1$. For rectangles this
follows by subtracting two initial segments of the equidistributed
sequence $n\xi\bmod1$. Upper and lower step sums then suffice, since
the discontinuities lie on finitely many line segments. For both signs
\[
 \int_0^1 G_\tau(t,v)\dd v=\frac{1-\cos(2\pi t)}{2\pi}.
\]
This follows by translation and integration of the sine and cosine
against $v-1/2$. The two tails may now be restored. The integral is
finite and positive, which proves the limit and the exponent.
\end{proof}

The perturbed weights violate the variation hypothesis by a factor
of order $N$. Indeed, uniformly in $n$,
\[
 b_{n+1}-b_n=2\eps\sin(\pi\xi)n^{-\sigma}
 \cos(2\pi n\xi+\pi\xi)+O(n^{-1-\sigma}).
\]
The absolute cosine averages to $2/\pi$ over $N\le n<2N$ by
equidistribution, and the errors sum to $O(N^{-\sigma})$.
Thus the block variation is $\asymp_{\xi,\eps,\sigma}N^{1-\sigma}$.
The example rules out a criterion based solely on the indicated
two-sided jump sizes. It leaves open weaker sufficient conditions
than the block variation bound.

\section{Simultaneous levels under translation}
Jaffard, Liao and Zhang \cite[p.~30 of the preprint]{JLZ}
propose the joint spectrum of a Hecke function and a translate of
another. The diagonal after normalization admits a countable version.
\begin{corollary}\label{cor:joint}
Let $(F_m)_{m\ge1}$ satisfy \eqref{eq:var}--\eqref{eq:jump},
with individual parameters $1<\sigma_m<2$, and let $y_m\in\R$.
For every nonempty open interval $I$ and $0\le t\le1/2$,
\[
 E_t=\{x\in I:h_{F_m}(x-y_m)=\sigma_m t\ \text{for every }m\}
 \quad\text{satisfies}\quad \dim_H E_t=2t .
\]
For $0<t<1/2$ we have $\hh^{2t}(E_t)=\infty$.
If all differences $y_m-y_1$ are rational, the normalized exponents
coincide at every point.
\end{corollary}
\begin{proof}
Let $v=1/t>2$ and $d=2/v$ in the interior case.
The set with irrationality exponent at least $v$ has dimension
at most $2/v$. Indeed on a bounded interval there are $O(q)$ relevant
fractions with denominator $q$, and the balls of radii $q^{-w}$
for $2<w<v$ give the bound $2/w$ by summation. Let $w\uparrow v$.
Exhaustion handles unbounded intervals. Corollary~\ref{cor:power}
therefore gives the upper bound from one coordinate.

For the reverse bound use Durand's large intersection theorems
\cite[Theorems 6.9 and 6.10]{Durand}. For each $m$ take the centers
$y_m+p/q$ with $p/q$ reduced and $q$ sufficiently large. Use the radii
and gauges
\[
 \rho_q=q^{-v}(2v\log q)^{1/d},\qquad
 g(r)=r^d/\log(1/r),\qquad h(r)=r^d .
\]
The radii are bounded and tend to zero. In every bounded interval
only finitely many centers have radius above a given positive
threshold. Both gauges are increasing near zero, with $g(r)/r$
and $h(r)/r$ nonincreasing there, so they are normalized in dimension
one. Moreover $h(r)/g(r)=\log(1/r)$ increases to infinity as $r$
decreases to zero. Since $0<\log(1/\rho_q)\le v\log q$ for large $q$,
we have $g(\rho_q)\ge2q^{-2}$.
By Dirichlet approximation the enlarged intervals cover almost
every point of $I$ infinitely often for each $m$.
Theorem~6.10 of \cite{Durand} puts each limsup set for the original
radii in $\mathcal G^g(I)$. By Theorem~6.9(1),(3) of \cite{Durand}
their countable intersection has full $\hh^d$-measure in $I$,
which is infinite since $d<1$.

Membership forces every shifted point to
be irrational with exponent at least $v$, since
$\rho_q=q^{-v+o(1)}$ and a fixed rational of denominator $b$
is at distance at least $1/(bq)$ from every distinct fraction.
For each shift remove the sets of exponents at least $v+1/k$,
$k\in\N$. Each has dimension at most $2/(v+1/k)<d$.
These countably many deletions preserve infinite $\hh^d$-measure.

For $t=1/2$ almost every point works, by the same covering bound
above exponent two and Dirichlet's theorem. For $t=0$ the intersection
of the translated sets of Liouville numbers is a dense $G_\delta$,
and one coordinate gives dimension zero. Finally, translation by
a rational of denominator $b$ increases approximation denominators
by at most a factor $b$ in either direction and preserves rationality.
This proves the last assertion.
\end{proof}
For an irrational difference of shifts the off-diagonal spectrum
is not determined by this argument.

\section{The two opening examples}\label{sec:finite}
\subsection{The contribution of \texorpdfstring{$355/113$}{355/113}}
For $r=10^{-7}$ we have
\[
 \frac{75593}{24062}<\pi-r<\frac{75948}{24175}<\pi<\pi+r<
 \frac{355}{113}.
\]
The outer fractions have determinant of absolute value one.
If $p/q$ lies strictly between them, the two integers
$24062p-75593q$ and $355q-113p$ are positive. Multiplying them by
$113$ and $24062$, respectively, and adding gives $q\ge24175$.
The mediant attains equality. Thus the ratio on the first page is
\[
 \frac{r}{2d}\left(\frac{24175}{113}\right)^{3/2}
 =586.5088026\ldots,\qquad d=355/113-\pi .
\]

In fact $355/113$ uniquely maximizes \eqref{eq:J} at $x=\pi$ for
every $10^{-9}\le r\le 350\cdot10^{-9}$ when $\sigma=3/2$.
Its contribution $W=113^{-3/2}\min(1,r/d)$ satisfies
$W>3.12\cdot10^{-6}$ and $W/r>2378$, by evaluating at opposite
ends of this range. For any other reduced $p/q$ with $q\le5000$,
the determinant bound gives $|p/q-\pi|\ge1/(113q)-d>0$.
Its contribution is at most
\[
 \frac{113r}{\sqrt q(1-113qd)}
 \le \frac{113r}{1-113\cdot5000d}<134r.
\]
For $q>5000$ the contribution is below $5000^{-3/2}<2.83\cdot10^{-6}$.
Thus the maximizing fraction remains fixed even as the interval
expands to include it.

\subsection{The two exponents at \texorpdfstring{$\xi$}{xi}}
The continued fraction $[0;1,1,\ldots]$ has bounded digits, so
$\xi$ is badly approximable. Corollary~\ref{cor:power} gives the
exponent $3/4$ for $H$ and attainment at that order. For $G$ use
Theorem~\ref{thm:counter} with $\eps=1/2$ and $\sigma=3/2$.
Integration by parts gives
\[
 \frac{1}{4\pi}\int_0^\infty\frac{1-\cos(2\pi t)}{t^{3/2}}\dd t
 =\int_0^\infty\frac{\sin(2\pi t)}{\sqrt t}\dd t=\frac12.
\]
For the last equality insert $e^{-st}$ with real $s>0$ and take the
imaginary part of $\sqrt\pi(s-2\pi i)^{-1/2}$, using the principal
branch. The tails from $T$ onwards are $O(T^{-1/2})$ uniformly in
$s$ by the Dirichlet test. Letting $s\downarrow0$ proves the claim.

\smallskip
\noindent\textit{Verification.}
The accompanying \texttt{verify\_pi.py} checks the displayed
inequalities by ball arithmetic in Arb \cite{Arb} and independently
enumerates least denominators at 350 radii. The program
\texttt{golden.py} bounds the normalized integral using a finite
Fresnel integral and an explicit tail estimate.
The program \texttt{envelopes.py} compares finite envelopes in 288
tests and checks 500 translated grids by rational arithmetic.
The directory \texttt{anc/} contains the programs, logs and instructions.

\clearpage
\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the complex geometry of integers, including the study of Davenport series. He approved the two opening examples to illustrate the role of distance and coefficient variation.

OpenAI's ChatGPT and Codex assisted with the modulus criterion, the oscillatory counterexample, proof review, numerical verification, figure and drafting. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\renewcommand{\bibliofont}{\small}

\end{document}